\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Counting p-groups with a fixed number of generators}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Counting $p$-groups with a fixed number of generators}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
We answer a 1999 question of Avinoam Mann by proving that for a fixed prime $p$ and integer $d\ge2$, the number of isomorphism classes of groups of order $p^m$ requiring exactly $d$ generators is $p^{((d-1)/2+o(1))m^2}$ as $m\to\infty$.
For groups generated by at most $d$ elements we obtain the same asymptotic, matching Andrei Jaikin-Zapirain's upper bound.
We count chains of normal subgroups of a free group that descend in small steps and are determined by their last term.
The theorem is proved in Lean.

This work has not yet been reviewed by experts.
The proofs, Lean formalization, review and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}\label{sec:intro}

Mann~\cite[Question~6]{Mann99} wrote $f(n,d)$ for the number of ``groups of order $n$ and $d$ generators'' and asked, for a prime $p$,
``Is there a constant $c(d)$ such that $f(p^k,d)=p^{c(d)k^2+o(k^2)}$, and what is the value of this constant?'' Mann did not specify whether $d$ must be minimal. We treat both counts.

\begin{theorem}\label{thm:main}
Let $p$ be a prime and let $d\ge2$ be an integer. Let $f(p^m,d)$ be the number of isomorphism classes of groups of order $p^m$ whose least number of generators is $d$. Then
\[
  \lim_{m\to\infty}\frac{\log_p f(p^m,d)}{m^2}=(d-1)/2.
\]
The same limit holds for $g(p^m,d)$, the number of isomorphism classes of groups of order $p^m$ generated by at most $d$ elements.
\end{theorem}

Thus $c(d)=(d-1)/2$ is independent of $p$.
For the count in the question, Mann~\cite[Theorem~3]{Mann99} deduced from results of McIver, Neumann and Mann that the base-$p$ logarithm divided by $m^2$ has positive liminf and limsup at most $d/2$.
For $m^{-2}\log_p g(p^m,d)$, Jaikin-Zapirain~\cite[Theorem~1.4 and \S3]{JZ04} bounded the liminf below by $(d-1)/4$ and the limsup above by $(d-1)/2$.

Each group counted by $g$ is a quotient of the free group $F$ of rank $d$.
For $T$ normal of index $p^N$, let $T^p$ be generated by $p$-th powers in $T$ and $[T,F]$ by commutators with $F$.
The $\mathbb F_p$-space $T/T^p[T,F]$ has dimension at most $d+(d-1)N$ (Lemma~\ref{lem:upper}). Since $T/T^p[T,F]$ is central in $F/T^p[T,F]$, each subspace lifts to a normal subgroup of $F$ between $T^p[T,F]$ and $T$.

Jaikin-Zapirain counts normal subgroups of a free pro-$p$ group in one step from a subgroup of index about $p^{m/2}$.
We descend from a term $D_n$ of the mod-$p$ dimension series (Section~\ref{sec:ranks}) to index $p^m$ in small steps.
At index $p^N$, Lemma~\ref{lem:lower} gives a space of dimension roughly $(d-1)N$.
A small step of codimension $s$ raises $N$ by $s$ and gives roughly $p^{s(d-1)N}$ choices. Summing $s(d-1)N$ over the steps gives $(d-1)m^2/2$ to leading order.
Starting with $W_0=D_n$, we require $W_{i+1}D_{n+i}=W_i$ at each step. Thus the endpoint determines the entire chain, avoiding double counting.

\section{Two bounds on ranks}\label{sec:ranks}

Let $F$ be the free group on $x_1,\dots,x_d$, where $d\ge1$, and write $\log$ for $\log_p$.
We use $[a,b]=aba^{-1}b^{-1}$ and write $W^*=W^p[W,F]$ for $W$ normal in $F$.

\emph{Remark.} If $T\ge T'\ge Z$ are normal in $F$, with $[T,F]\le T'$ and $[T',F]\le Z$, then $[T,F]Z/Z$ is central in $F/Z$. Hence each map $t\mapsto[t,x_k]Z$ is a homomorphism on $T$ that is trivial on $T'$, and the images of these $d$ homomorphisms generate $[T,F]Z/Z$. For finite $|T:T'|$ this gives $|[T,F]Z:Z|\le|T:T'|^d$.

\begin{lemma}\label{lem:upper}
Let $p$ be a prime and let $W$ be a normal subgroup of index $p^N$ in the free group $F$ of rank $d\ge1$. Then $\log|W:W^p[W,F]|\le d+(d-1)N$.
\end{lemma}

\begin{proof}
Induct on $N$. For $N=0$, $F/F^*$ is elementary abelian of rank $d$. For $N>0$, it suffices to find a normal $T>W$ with $\log|T^*:W^*|\le d\log|T:W|$, because
\[
  \log|W:W^*|=\log|T:T^*|+\log|T^*:W^*|-\log|T:W|
\]
and induction applies to $T$.

Let $P_0=F$ and $P_{j+1}=P_j^*$. Since $F/W$ is a finite $p$-group, there is a least $j$ with $P_{j+1}\le W$. Let $y_i=x_i^{p^j}\in P_j$.

Suppose first that some $y_i$ is not in $W$, and let $T=W\langle y_i\rangle$. Then $T$ is normal, $|T:W|=p$ and $T^*\le W$. Since $W/W^*$ is central in $F/W^*$, the group $T/W^*$ is abelian, so $t\mapsto t^pW^*$ is a homomorphism on $T$, trivial on $W$. Its image and those of the homomorphisms $t\mapsto[t,x_k]W^*$ generate $T^*/W^*$. The homomorphism with $k=i$ is trivial, because $y_i$ commutes with $x_i$. Each of the other $d$ homomorphisms has an image of order at most $p$, so $|T^*:W^*|\le p^d$.

Now suppose that every $y_i$ is in $W$, and let $T=WP_j$. Then $[T,F]\le W$.
We show by induction on $h\ge0$ that $P_h$ is generated modulo $P_{h+1}$ by the $x_i^{p^h}$ and commutators $c=[v,x]\in P_h$ with $v^p\in P_h$.
Modulo $[P_h,F]$, both $c$ and $v^p$ are central, so $v=c\,xvx^{-1}$ gives $v^p=c^p x v^p x^{-1}=c^p v^p$. Hence $c^p\in[P_h,F]$.
For $h=0$ the $x_i$ suffice. Since $P_h/[P_h,F]$ is abelian and $P_{h+1}^p\le P_{h+2}$, $p$-th powers induce a homomorphism from $P_h/P_{h+1}$ onto $P_{h+1}/([P_h,F]P_{h+2})$.
The commutators $c$ map to $1$, leaving the $x_i^{p^{h+1}}$ as generators. The generators $[v,x]$ of $[P_h,F]$ with $v\in P_h$ satisfy $[v,x],v^p\in P_{h+1}$, proving the induction step.

Since $y_i\in W$ and $P_{j+1}\le W$, the abelian group $T/([T,F]W^*)$ is generated by the images of $W$ and the $c$ for $h=j$, all killed by $p$. Thus $T^*=[T,F]W^*$ and $|T^*:W^*|\le|T:W|^d$ by the remark.
\end{proof}

Let $I$ be the augmentation ideal of $\mathbb F_pF$, consisting of elements whose coefficients sum to zero. The terms $D_n=\{g\in F:g-1\in I^n\}$ of the mod-$p$ dimension series satisfy $D_0=D_1=F$, $[D_n,F]\le D_{n+1}$ and $D_n^p\le D_{pn}$, and their indices are powers of $p$. Let $S_n=\log|F:D_n|$.

\begin{lemma}\label{lem:lower}
Let $p$ be a prime and let $W$ be a normal subgroup of index $p^N$ in the free group $F$ of rank $d\ge1$, with $D_k\le W$ for some $k\ge0$. Then
\[
  \log|W:[W,F]D_{k+1}|\ge(d-1)N-(dS_k-S_{k+1}).
\]
\end{lemma}

\begin{proof}
For a normal subgroup $U\ge D_k$ put $U^\circ=[U,F]D_{k+1}$. If $U\ge U'\ge D_k$ are normal and $[U,F]\le U'$, then $|U^\circ:U'^\circ|\le|U:U'|^d$ by the remark, so $\log|F:U^\circ|-d\log|F:U|$ does not increase from $U$ to $U'$.
Apply this along $W=W\cap D_0\ge W\cap D_1\ge\dots\ge W\cap D_k=D_k$. Since $D_k^\circ=D_{k+1}$, we get $S_{k+1}-dS_k\le\log|F:W^\circ|-dN$, which is the claim.
\end{proof}

The error in Lemma~\ref{lem:lower} is small, because
\begin{equation}\label{eq:growth}
  S_{k+1}\le dS_k+d\quad\text{for all }k\ge0,\qquad\text{and}\qquad \lim_{k\to\infty}S_{k+1}/S_k=d\quad\text{if }d\ge2.
\end{equation}
The first part is Lemma~\ref{lem:upper} for $W=D_k$, since $D_k^*\le D_{k+1}$. It gives $S_k\le2d^k$ for $d\ge2$.
For the limit, set $\delta_j=S_{j+1}-S_j$. In this notation Jennings's theorem~\cite{Jennings41} gives the product below for $\sum_{n\ge0}\dim_{\mathbb F_p}(I^n/I^{n+1})t^n$ in finite $p$-groups. Apply it to $F/D_{N+1}$, $N\ge1$. The kernel of the quotient map $\mathbb F_pF\to\mathbb F_p(F/D_{N+1})$ is generated by $g-1$ for $g\in D_{N+1}$, so lies in $I^{N+1}$. Thus the map preserves $I^j/I^{j+1}$ and $D_j/D_{j+1}$ through degree $N$.
The inverse maps $x_i\mapsto1+X_i$ and $X_i\mapsto x_i-1$ identify $\mathbb F_pF/I^{n+1}$ with the free associative algebra on $X_1,\dots,X_d$ truncated above degree $n$. Each $1+X_i$ is a unit there. Thus the $d^n$ words of length $n$ form a basis of $I^n/I^{n+1}$.
Hence coefficientwise
\[
  \prod_{j\ge1}\bigl(1+t^j+t^{2j}+\dots+t^{(p-1)j}\bigr)^{\delta_j}=\sum_{n\ge0}d^nt^n .
\]
Taking logarithmic derivatives and multiplying by $t$ gives $\sum_{j\mid n}j\delta_j-\sum_{pj\mid n}pj\delta_j=d^n$ for $n\ge1$. The terms with $j\le n/2$ add up to $O(nS_{\lfloor n/2\rfloor+1})=O(nd^{n/2})$, so $n\delta_n/d^n\to1$, and~\eqref{eq:growth} follows.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $a_m$ count normal subgroups of index $p^m$ in $F$. Each class counted by $g(p^m,d)$ gives between one and $p^{dm}$ kernels by the choice of images of $x_1,\dots,x_d$, so
\begin{equation}\label{eq:reduction}
  p^{-dm}a_m\le g(p^m,d)\le a_m .
\end{equation}

\emph{Upper bound.}
Every normal $W$ of index $p^{m+1}$ lies in a normal $U$ of index $p^m$ with $U^*\le W$. Then $W/U^*$ is the kernel of a homomorphism $U/U^*\to\mathbb Z/p$. Lemma~\ref{lem:upper} gives at most $p^{d+(d-1)m}$ choices per $U$, so $a_{m+1}\le p^{d+(d-1)m}a_m$ and
\begin{equation}\label{eq:upper}
  \log a_m\le dm+(d-1)\frac{m(m-1)}2 .
\end{equation}

\emph{Chains.}
Let $d\ge2$. Fix $K\ge1$, and let $n\ge K+1$. Given positive integers $s_0,\dots,s_{K-1}$, we consider chains $D_n=W_0>W_1>\dots>W_K$ such that for $0\le i<K$, with $W_i^\circ=[W_i,F]D_{n+i+1}$,
\[
  W_i^\circ\le W_{i+1}\le W_i,\qquad |W_i:W_{i+1}|=p^{s_i},\qquad W_{i+1}D_{n+i}=W_i .
\]
By induction, each $W_i$ is normal in $F$ and contains $D_{n+i}$. The last condition recovers each $W_i$ from $W_{i+1}$, so all endpoints $W_K$ are distinct. Write $N_i=\log|F:W_i|=S_n+s_0+\dots+s_{i-1}$.

We have $W_i^p\le D_n^p\le D_{pn}\le D_{n+i+1}$, so $W_i^*\le W_i^\circ$, and $V=W_i/W_i^\circ$ is a vector space over $\mathbb F_p$. Let $r_i$ be its dimension and let $e_i$ be the dimension of the image $E$ of $D_{n+i}$ in $V$.
If $s_i\le e_i$, there are at least $p^{s_i(r_i-s_i)}$ choices for $W_{i+1}$. Indeed, let $C\le E$ have dimension $s_i$. Every complement of $C$ in $V$ has codimension $s_i$ and spans $V$ together with $E$, and there are $p^{s_i(r_i-s_i)}$ complements.

\emph{Bounds for $r_i$ and $e_i$.}
Let $n\to\infty$ with $K$ fixed. The estimates here are uniform over all chains. By~\eqref{eq:growth}, $dS_{n+i}-S_{n+i+1}=o(S_n)$ for $0\le i\le K$. Hence Lemma~\ref{lem:lower} gives
\begin{equation}\label{eq:rank}
  r_i\ge(d-1)N_i-o(S_n).
\end{equation}
We have $e_0=S_{n+1}-S_n=(d-1)S_n+o(S_n)$ since $W_0^\circ=D_{n+1}$.
For $i\ge1$, $W_{i-1}=W_iD_{n+i-1}$ implies $[W_{i-1},F]\le[W_i,F]D_{n+i}$. Thus $W_i^\circ D_{n+i}=W_{i-1}^\circ$ and $e_i=\log|F:W_i^\circ|-\log|F:W_{i-1}^\circ|$.
The first term is at least $dN_i-o(S_n)$ by~\eqref{eq:rank}, the second at most $dN_{i-1}+d$ by Lemma~\ref{lem:upper} since $W_{i-1}^*\le W_{i-1}^\circ$. Hence
\begin{equation}\label{eq:supply}
  e_i\ge ds_{i-1}-o(S_n)\qquad(1\le i<K).
\end{equation}

\emph{Lower bound.}
Fix an integer $A\ge4$ and set $K=4Ad$. Choose $n$ maximal with $AS_n\le m$. Then $n\to\infty$ as $m\to\infty$ and $m<AS_{n+1}\le Ad(S_n+1)$ by~\eqref{eq:growth}.
Write $m-S_n=Kq+b$, $0\le b<K$. Set $s_0=q+b$ and $s_i=q$ for $1\le i<K$, so $N_K=m$.
For large $m$, we have $cm\le q\le m/K<(S_n+1)/4$ for some $c=c(A,d)>0$.
So $s_0\le e_0$, and $s_i\le e_i$ for $i\ge1$ by~\eqref{eq:supply}.
We have $r_0\ge s_0$. For $i\ge1$, $N_i\ge S_n+iq$ and~\eqref{eq:rank} give $r_i-s_i\ge(d-1)(S_n+iq)-q-o(m)\ge(d-1)iq-o(m)$.
This gives
\[
  \log a_m\ge\sum_{i=1}^{K-1}q\bigl((d-1)iq-o(m)\bigr)=\frac{d-1}2\Bigl(1-\frac1K\Bigr)(Kq)^2-o(m^2).
\]
Since $Kq\ge(1-1/A)m-K$, the lower limit of $m^{-2}\log a_m$ is at least $\frac{d-1}2(1-\frac1K)(1-\frac1A)^2$. Let $A\to\infty$. With~\eqref{eq:reduction} and~\eqref{eq:upper}, this proves the theorem for $g(p^m,d)$.

\emph{Exactly $d$ generators.}
The number $f(p^m,d)$ in Theorem~\ref{thm:main} is $g(p^m,d)-g(p^m,d-1)$. By~\eqref{eq:reduction} and~\eqref{eq:upper} with $d-1$ in place of $d$, we have $\log g(p^m,d-1)\le\frac{d-2}2m^2+O(m)$. Thus $g(p^m,d)/2\le f(p^m,d)\le g(p^m,d)$ for large $m$, so their base-$p$ logarithms divided by $m^2$ have the same limit. \qed

\section{Formal verification}\label{sec:lean}

The Lean~4 proofs~\cite{Code} use Mathlib and the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Lean proves the product formula used in~\eqref{eq:growth} and assumes no cited theorem.
Lemmas~\ref{lem:upper} and~\ref{lem:lower} are \texttt{Challenge.rank\_upper} and \texttt{Challenge.rank\_lower}, respectively. Theorem~\ref{thm:main} reads
\begin{quote}\small\ttfamily
theorem count\_limit (p d : $\mathbb{N}$) (hp : p.Prime) (hd : 2 $\le$ d) :\\
\hspace*{1em}Tendsto (fun m : $\mathbb{N}$ => Real.logb p (count (p \textasciicircum{} m) fun G =>\\
\hspace*{3em}GenBy G d $\land$ $\forall$ k < d, $\neg$ GenBy G k) / (m : $\mathbb{R}$) \textasciicircum{} 2)\\
\hspace*{2em}atTop ($\mathcal{N}$ (((d : $\mathbb{R}$) - 1) / 2)) $\land$\\
\hspace*{1em}Tendsto (fun m : $\mathbb{N}$ => Real.logb p (count (p \textasciicircum{} m) fun G => GenBy G d) /\\
\hspace*{3em}(m : $\mathbb{R}$) \textasciicircum{} 2) atTop ($\mathcal{N}$ (((d : $\mathbb{R}$) - 1) / 2))
\end{quote}
Here \texttt{Tendsto u atTop ($\mathcal N$ L)} means $\lim_{m\to\infty}u(m)=L$ for fixed $p,d$, with rate possibly depending on both.
For $n=p^m$, \texttt{count n P} counts group structures on $\{0,\dots,n-1\}$ satisfying \texttt{P}, up to isomorphism. Relabeling gives every group of order $n$. In \texttt{Challenge.count\_limit}, \texttt{GenBy G k} means that a $k$-tuple generates \texttt{G}, allowing repetitions. The first limit concerns groups needing exactly $d$ generators, the second those needing at most $d$.

\end{document}